\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[final,hidelinks]{hyperref}
\usepackage[expansion=false]{microtype}
\hypersetup{
 pdftitle={Choosing restrictions for learning monotone decision trees},
 pdfauthor={Nazeeh Abdul-Hadi},
 pdfsubject={Learning with membership queries under uniform error},
 pdfkeywords={Decision trees, monotone functions, restrictions, random sampling}}
\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\eps}{\varepsilon}
\newcommand{\bits}{\{0,1\}}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ee}{\mathbb E}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\calL}{\mathcal L}
\newcommand{\calD}{\mathcal D}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\title[Choosing restrictions for learning decision trees]{Choosing restrictions for learning\\monotone decision trees}
\author{Nazeeh Abdul-Hadi}
\date{}
\subjclass[2020]{68Q32, 68Q17, 06E30}
\keywords{Decision trees, monotonicity, membership queries}
\begin{document}
\begin{abstract}
One way to learn a decision tree is to list possible descriptions
of the function remaining at a node, then assemble subtrees from
the list. We give a search that first chooses a distribution on
faces of the Boolean cube. Each set of coordinates receives a
score from the probability of having to read the entire set on a
random face. The scores sum to at most the leaf count, even when
the learner uses membership queries to choose the distribution.

We give increasing targets with $s$-leaf trees for which a single
set of score at least $1/s$ per node suffices after choosing the
distribution from oracle answers. For a polynomial-size catalogue
chosen independently of the target, inverse-polynomial scores
require a union of order $\log\log s/\log\log\log s$ sets.
Below this scale two local optimization procedures can return only
a constant, even with exact measurements and substantial lookahead.
We also determine the tradeoff between the score and the number of
groups reached by one set. These separations concern the choice
of search states. Polynomial-time learning of unrestricted increasing
targets remains open.
\end{abstract}
\maketitle

\section{Introduction}

Consider the disjunction of many conjunctions on disjoint groups
of bits. After a zero has ruled out a group, a record of one zero
suffices to rule it out again. A search for small decision trees
would benefit from finding such records. Yet a uniform random
completion is unlikely to reveal that all the records matter
together. This would require every other bit of many long
conjunctions to be one.

Increasing the probability of a one helps in this example.
We add a threshold on a different group of coordinates. When
too many of these other coordinates are one, the answer is
already positive. Sampling must now accommodate the two competing
effects. We show that, even if the learner can use arbitrary
correlations in the random faces, a polynomial list of sampling
laws chosen before seeing the target can be inadequate. We also
give an algorithm that chooses just one product law from oracle
answers and succeeds on the same examples.

The model is the monotone case of the question of Blanc, Lange,
Qiao and Tan~\cite[Section~4]{problem}. The learner receives $n$,
a leaf bound $s\ge1$, a rational $0<\eps<1$ and access to a fixed
increasing function $f\colon\bits^n\to\bits$ by adaptive membership
queries. The promise is that $f$ has an ordinary decision tree
with at most $s$ leaves. The goal is to write such a tree, allowing
polynomial growth in size and uniform error at most $\eps$, with
probability at least $2/3$ in $\poly(n,s,1/\eps)$ total time.
Each internal node tests one coordinate. Every copy of a subtree
counts. The returned function need not be increasing.

\subsection{Search states}
For a partial assignment $\rho$, let $f_\rho$ overwrite the
specified coordinates by their prescribed values before evaluating
$f$. It is a function on the full cube. Write $\dist$ for the
probability of disagreement on a uniform input. At a node of a
tree with path $\pi$, the remaining function $f_\pi$ may equal
or nearly equal $f_\rho$ even when the two assignments are quite
different. We call $f_\rho$ a representative.

For a Boolean function $g$ let
\[
 q_g(S)=\min_{T:\,T=g}\Pr[S\subseteq Q_T(X)],
\]
where $Q_T(X)$ is the set of coordinates tested on a uniform
input $X$. The minimum is over all exact trees with no size
constraint. Each set can have a different minimizing tree.
The search in~\cite{forget} uses sets with large $q_f(S)$.

A face fixes some bits to zero or one and leaves the rest free.
For a law $D$ on faces define
\begin{equation}\label{eq:score}
 B_D(S)=\ee_{\rho\sim D}\big[
  \ind_{\{S\text{ free in }\rho\}}q_{f_\rho}(S)\big].
\end{equation}
The target $f$ is understood. The original score is the case of
the full cube. Given a threshold $\tau$, call $S$ available if
$B_D(S)\ge\tau$. With several laws we allow all sets available
under any of them. The table for parameter $k$ consists of the
two constants and every $f_\sigma$ whose assigned coordinates
lie in a union of at most $k$ available sets. We call the sets
\emph{masks}. Their elements may be assigned either bit. The
random faces used to find masks do not restrict the values used
in the table.

\begin{theorem}[Learning with random faces]\label{th:upper}
Fix a law $D$ after any preliminary oracle queries. Let $k\ge1$,
$0<\tau\le1$ and $L=\min(n,\cl{\log_2(4s/\eps)})$.
Suppose some exact tree with fresh tests and at most $s$ leaves,
truncated at depth $L$, admits table entries $g_v$ at its
internal nodes, with $g_{\rm root}=f$ when the root is internal,
such that
\begin{equation}\label{eq:budget}
 E=\sum_{v\ {\rm internal}}2^{-\operatorname{depth}(v)}
                    \dist(f_{\pi_v},g_v)\le\eps/4 .
\end{equation}
With independent samples from $D$, a learner returns a tree of
at most $s$ leaves and uniform error at most $\eps$ with
probability at least $5/6$. If the hypothesis fails the learner
may report failure. Any returned tree still meets the size and
error bounds. After preprocessing the total time is
\[
                 (2s/\tau)^{O(k)}\poly(n,s,1/\eps,1+T_D),
\]
where $T_D$ bounds the time for one draw, including oracle calls.
This theorem allows arbitrary Boolean targets.
\end{theorem}

We use a fixed accuracy in the separation below. Binary logarithms
are denoted by $\log$, and $\ln$ denotes the natural logarithm.
For quantities depending on $w$ we take $w$ to infinity.
Fix $0<\eps<1/2$ and choose
\[
 \ln 2<\lambda<\min(1,-\ln\eps),\qquad
 m=\fl{\lambda 2^w},\qquad H=\cl{m\log(w+1)}.
\]
Set $n=mw+H$ and $s=2^{2H}$. On $m$ disjoint groups $X_i$ of
$w$ data bits each and $H$ other positions $U$, use the target
\begin{equation}\label{eq:target}
 F=\ind_{\{\sum_{i\in U}x_i\ge\cl{3H/4}\}}
       \ \lor\ \bigvee_{i=1}^m \bigwedge_{j\in X_i}x_j .
\end{equation}
We call the first condition the guard. A permutation hides all positions.
The function is increasing. Reading the guard bits, then testing
the conjunctions in sequence if necessary, uses at most
$2^H(w+1)^m\le s$ leaves.

\begin{theorem}[Choosing the distribution]\label{th:main}
The following hold for the targets~\eqref{eq:target}.
\begin{enumerate}
\item Using only $n,s,\eps$ and membership queries, a randomized
polynomial-time trial chooses a product law and learns with
probability at least $2/3$. On its successful discovery event,
$k=1$ and $\tau=1/s$ suffice for exact representatives.
\item Fix $C\ge1$. For any catalogue of at most $s^C$ face laws
fixed independently of the hidden permutation, with probability
$1-o(1)$ over the permutation the following holds simultaneously
for all $\tau\ge s^{-C}$. If $k\le c_{\eps,C} w/\log w$, then
every tree of error at most $\eps$ reaches, with probability at least
a positive constant, an internal node where both its own remaining function
and that of the target have distance at least a positive constant
from every table entry. The constants may depend on $\eps$ and
the chosen $\lambda$.
\item Under the same condition, both optimization procedures of
Section~\ref{sec:collapse} return only the constant one before
validation. This holds even with exact population losses and
blocks of up to $c_{\eps,C}m$ tests in depth at each step.
The uniform error exceeds $\eps$.
\item For the single full-cube law, $k=O(w/\log w)$ and
$\tau=1/s$ suffice for exact representatives of the displayed
comparison tree. Thus the order of the number of masks needed
at polynomial thresholds is sharp.
\end{enumerate}
\end{theorem}

Here and below a sufficient construction of exact representatives
refers to all internal nodes of a comparison tree, which may then
be truncated. We have $w=\Theta(\log\log s)$. The lower bound on
$k$ does not exclude other ways to generate or use states. In
particular, if given the hidden partition one could simply use the
displayed comparison tree. The separation distinguishes
representation and optimization rules on targets for which
learning itself is possible.
\subsection{Prior work and scope}
The learner of Blanc et al.~\cite{blqt} searches for tests at
restrictions of a target. For monotone targets their learner
even works from uniform examples. Wang~\cite[Lemma~I.1]{wang}
shows that a table of approximations to remaining functions is
enough, and explains how to remove repeated tests by comparing
the two constant substitutions in a child. His
Theorem~V.2 gives a lower bound for tables described by a few
global minimal certificates. It allows arbitrary replacement
of the previous query positions and answers. We use a related
method of cutting at a random path prefix and testing on an
independent input. The sets permitted in our lower bound are
defined by a different criterion.

The score $q$ and the transition cost used below are
from~\cite{forget}. That paper separates actual query histories
from representatives on the same targets, using a constraint on
whole paths. Here the obstruction persists for the representatives
themselves. Our new results concern finding them by sampling
faces, the loss of efficiency when the sampling laws are fixed
in advance, and the behavior of two optimization rules under
this constraint. We use the tribes function of Ben-Or and
Linial~\cite{tribes} as the data part of~\eqref{eq:target}.

\section{Sampling and assembly}\label{sec:learn}

\subsection{The counting budget}
For a table $g$ on coordinates $S$, let $j(g,S)$ be the least
fraction of inputs on which an exact tree has to test all of $S$,
minimizing over the tree. On the empty set this is one. On a
nonempty set with constant output it is zero. Otherwise minimize
over first tests the average of the two smaller values. This costs
$2^{O(|S|)}$ time by storing values for the $3^{|S|}$ subcubes.

\begin{lemma}\label{le:face}
The score in~\eqref{eq:score} decreases weakly under adding
coordinates, and
\[
              \sum_S B_D(S)\le s,\qquad
              B_D(S)\le s2^{-|S|}.
\]
Sample a face $\rho$, then complete its free positions by
independent fair bits to get $z$. Use zero if $S$ is not free.
Otherwise evaluate the $S$-table of $f$ at the exterior given by
$z$ and return its $j$-value. This is an unbiased estimator.
\end{lemma}
\begin{proof}
Fix a face. A tree restricted to it can be evaluated by
shortcutting the fixed tests, so the resulting function has a
tree $T$ of size at most $s$. Suppress repetitions along paths.
Denote the set of tests on the path of $X$ by $Q_T(X)$. Then
\[
 \sum_S q_{f_\rho}(S)
 \le \ee_X\sum_{S\subseteq Q_T(X)}1
 =\ee_X2^{|Q_T(X)|}=|T|\le s.
\]
Indeed a leaf at depth $d$ accounts for mass $2^{-d}$. The
probability of testing a set can only fall when the set is enlarged,
for every exact tree. This remains true after minimizing, inserting
the indicator of being free and averaging over faces. Summing over
all subsets of one set gives the second inequality.

If $S$ is free, fixing a particular exterior in any exact tree and
shortcutting its tests leaves a tree on $S$. Thus the average of
the table minima is a lower bound on $q_{f_\rho}(S)$. Reading the
exterior first, then using a minimizing tree on each resulting
table, attains it. This proves the estimator formula.
\end{proof}

\subsection{Collecting a table}
Use
\[
                   N=\cl{8(n+4)/\tau^2}
\]
independent pairs $(\rho,z)$, conditional on the preprocessing,
shared across prospective sets. By Hoeffding's
inequality~\cite{hoeffding}, the estimates for \emph{all} sets
are within $\tau/4$ with probability at least
$1-2^{n+1}e^{-(n+4)}>5/6$. This includes sets chosen adaptively
after seeing estimates for others. Start with the empty set and
test every one-bit extension of every accepted set, without
duplication, through size $\fl{\log(s/\tau)}$. Accept estimates
at least $3\tau/4$. Abort if more than $2s/\tau$ sets are accepted.
On the simultaneous event every available set is found, since
all its subsets are also available. Every accepted set has score
at least $\tau/2$, so there is no abort on this event.

Close the accepted family under subsets. Include every function
obtained by overwriting bits on a union of at most $k$ of these
sets, and the two constants. This takes $(2s/\tau)^{O(k)}$
operations up to polynomial factors in $n,s,1+T_D$. Indeed
there are at most $s/\tau$ subsets per acceptance and at most
$(s/\tau)^k$ assignments per union. The caps apply also when
the estimates fail. For a catalogue one can combine the
collections, increasing $N$ to include the logarithm of the
number of batches in the union bound.

\subsection{A product law}
For parameters $p_i\in[0,1]$ leave bit $i$ free independently
with probability $2\min(p_i,1-p_i)$, fixing it otherwise to the
more likely value of a Bernoulli variable of mean $p_i$. In the
completed word the bits are independent with means $p_i$. Thus
\begin{equation}\label{eq:product}
 B_D(S)=\left(\prod_{i\in S}2\min(p_i,1-p_i)\right)
         \ee_{z\sim p} j(f_{z\text{ off }S},S).
\end{equation}
We used independence of the exterior from the event that $S$
is free. The deterministic prefactor can replace the random
indicator in the estimator. Each estimate is still an average
of numbers in $[0,1]$. The laws in the algorithms below have
dyadic parameters, so each draw needs only a bounded number of
random bits.

\subsection{From the table to an ordinary tree}
We recall the argument of~\cite[Section~3]{forget}, since the
particular objective will matter in the lower bound. Use the two
constant entries as well as the restrictions in the table.
Start at entry $f$. A plan at entry $g$ can stop with label $b$
at cost $\dist(g,b)$. Alternatively it tests a coordinate $i$
and uses an arbitrary entry $h_b$ on each outcome $b$, paying
$\dist(g_{i=b},h_b)$ for the transition to that child. Each
charge is multiplied by $2^{-d}$ where $d$ is the depth of the
leaf or the lower endpoint of the edge. These are the weights
even if the plan repeats a test. All distances are on the original
uniform cube.

\begin{lemma}\label{le:charge}
For any comparison tree with fresh tests, error $e$, depth at
most $L$ and at most $s$ leaves, a choice of internal entries as
in~\eqref{eq:budget} gives a plan of cost at most $e+2E$ within
both budgets. A minimum-cost plan using empirical distances
accurate to $\xi$ can be converted to a fresh ordinary tree of
error at most $e+2E+(4L+2)\xi$, provided the distances used
in the conversion also have accuracy $\xi$.
\end{lemma}
\begin{proof}
Use the comparison tests and assign a constant equal to the
output at each leaf. At a node $v$ the two outgoing discrepancies
between the sections of $g_v$ and those of $f_{\pi_v}$ average to
$\dist(g_v,f_{\pi_v})$. By the triangle inequality the transition
costs at that node are bounded by these discrepancies plus the
errors at the two child entries, with their respective weights.
Thus internal errors are charged at most twice and leaf errors
once. If the root is a leaf, charge the error there directly.

Write $\widehat d$ for the estimated distance. The minimum
$C_{j,a}(g)$ at remaining depth $j$ and leaf budget $a$ is
obtained by comparing the two stop costs with the values
\[
  \frac12\sum_{b=0}^1\min_h
        \big(\widehat d(g_{i=b},h)+ C_{j-1,a_b}(h)\big)
\]
for all tests and positive allocations $a_0+a_1\le a$ when
$j\ge1$. The empirical optimum is at most $e+2E+(L+1)\xi$.
Expand a minimizing plan separately at each occurrence, with
at most $s$ leaves in total by the allocations. In a child of a
test of $i$, replace every subsequent probe of $i$ by the same
constant. Try both constants and use the better measured child
against $g_{i=b}$, independently on each branch. The better
true error is at most the error before replacing, by averaging
over the two constants since $g_{i=b}$ ignores $i$. The measured
choice costs at most $2\xi$ more. This is Wang's two-choice
step~\cite[Lemma~I.1]{wang}.

Working from the bottom up, the converted child is fresh before
this replacement. The replacement preserves freshness and only
removes occurrences. At remaining depth $j$, true loss against
the current entry is at most the empirical plan cost plus
$(3j+1)\xi$. At a stop this follows from the terminal estimate.
At a split, the triangle inequality pays for the child loss
and the edge discrepancy. An additional $\xi$ for that edge
and $2\xi$ for the choice of replacement give the induction.
This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:upper}]
Conditional on successful collection, the required comparison
has $e\le s2^{-L}\le\eps/4$ when $L<n$. Indeed, at most $s$
distinct nodes are present at the cutoff. When $L=n$ no
truncation error is needed. Take $\xi=\eps/(32(L+1))$.

One common multiset with parity bias at most $\xi/s^2$ suffices
for all the distance estimates, including final validation. Each
disagreement is a disjoint union of at most $s^2$ subcubes by
pairing leaves. A subcube indicator is a product of literal
indicators, with sum of absolute Fourier coefficients one, so
its estimate has error at most the bias. For completeness, the
construction of Alon et al.~\cite[Construction~3]{aghp} uses
the coordinates $\ell(ba^j)$, $0\le j<n$, on ordered pairs
of elements of a field of size $Q$ a power of two larger than
$ns^2/\xi$. Here $\ell$ is a nonzero binary linear functional.
For any nonempty parity, averaging in $b$ gives zero unless $a$
is a root of a fixed nonzero polynomial of degree at most $n-1$.
Take the least such $Q\ge2$. The field can be constructed by
testing monic binary polynomials for factors through half their
degree in time polynomial in $Q$. For $n=0$ one membership
suffices.

Output the converted tree only if its estimated error plus $\xi$
is at most $\eps$. This is always sound. On the collection event
the acceptance test passes by Lemma~\ref{le:charge}, since
$e+2E+(4L+4)\xi\le7\eps/8$. There are at most $(L+1)s$ entries
of the recurrence per table function, and all choices at a
state take polynomial time in the table size and other displayed
parameters. The empirical distances have denominator the size
of the multiset. At depth budget $j$ one further factor $2^j$
suffices for plan costs. These bounds include bit operations,
with the usual additional polynomial for reading rational
parameters. They apply to the expanded tree, including paths of
small probability.
\end{proof}
\section{Choosing a law from oracle answers}\label{sec:positive}

Write $p=2^{-w}$, $T=\cl{3H/4}$ and
$A=\binom{H-1}{T-1}$. For a data mask $S$ let $d=|S|$ and let
$u$ count the groups it meets. Write $Z$ for the number of ones in $U$. The guard fails with probability
tending to one, since the fraction of ones converges in probability
to $1/2$. Thus with the notation of Theorem~\ref{th:main},
\begin{equation}\label{eq:beta}
  \beta=\Pr[F=0]=\Pr[Z<T](1-p)^m\longrightarrow
      b=e^{-\lambda}\in(\eps,1/2).
\end{equation}

\begin{lemma}[Exact score]\label{le:exact}
Leave the guard free and use~\eqref{eq:product} with common
mean $z\in[1/2,1)$ on the data. Then
\begin{equation}\label{eq:guard}
 B_D(U\cup S)=
 [2(1-z)]^d z^{uw-d}(1-z^w)^{m-u}
                \frac{2A}{2^{H+d}}.
\end{equation}
For the full-cube law and $S$ nonempty on the data alone,
\begin{equation}\label{eq:bare}
 q_F(S)=\Pr[Z<T]\,2^{1-wu}(1-p)^{m-u}.
\end{equation}
\end{lemma}
\begin{proof}
To need all the variables of $U\cup S$, the exterior bits of
each met group must be one and all untouched groups must fail.
If the first condition fails, a bit in $S$ is irrelevant.
If the second fails, the table is constant. The probability
of the two conditions is $z^{uw-d}(1-z^w)^{m-u}$.

On this event the table is the OR of the guard and $u$
conjunctions on disjoint nonempty sets. We claim that the least
number of full-depth leaves on $H+d$ bits is $2A$. The coefficient
of the product of all guard variables in the multilinear polynomial
of the guard is
\[
 \sum_{j=T}^H(-1)^{H-j}\binom Hj
       =(-1)^{H-T}\binom{H-1}{T-1},
\]
by Pascal's identity. The full coefficient of the table has
the same absolute value, since the complement is the product
of the complemented guard and the complements of the conjunctions.
Each positive leaf omitting a bit contributes zero to the full
coefficient, and a full-depth leaf contributes $1$ or $-1$.
The same argument for the complemented table gives at least
$A$ full-depth leaves of each sign. We have removed repeated
tests before counting.

Read the guard in a fixed order until determined. For a decision
on the last guard bit the first $H-1$ must contain $T-1$ ones,
giving $A$ last-bit decisions. If $d=0$ this proves the claim.
If $d>0$ continue only on a negative guard, reading the groups
in sequence until one succeeds or all fail. To read every data
bit, all groups before the last must first fail at their last bit
and the last group must pass up to its last bit. Exactly two
data inputs have this property. Hence the whole tree has $2A$
full-depth leaves. Each has uniform mass $2^{-H-d}$ in the table.
Using~\eqref{eq:product} gives~\eqref{eq:guard}.

For~\eqref{eq:bare} the exterior must first give a negative
guard. On the corresponding data event the minimum number of
full-depth leaves is two by the same coefficient and order
arguments. Multiplying by $2^{-(uw-d)}(1-p)^{m-u}$ and the
conditional mass $2^{1-d}$ gives the result.
\end{proof}

\subsection{Representing the comparison}
In the tree described after~\eqref{eq:target}, retain all guard
answers so far. Once a data group fails, retain just one zero in it.
Retain the previous ones in the current unfinished group. The
omitted answers have no effect on the full-cube function.
Thus every internal representative uses at most $m+w$ data bits.
The assignments are to the actual coordinates. There is no need
for replacement by a different set of variables in this upper
bound.

For the full-cube law, the guard mask alone has score at least
$1/s$ by~\eqref{eq:guard} with $d=0$ and $z=1/2$, for large $w$.
Partition the met data groups into batches of at most
$\fl{H/w}$ groups. Each nonempty data mask of one batch has
score at least $1/s$ by~\eqref{eq:bare}. This uses at most
$1+\cl{m/\fl{H/w}}=O(w/\log w)$ masks, proving the last part
of Theorem~\ref{th:main}.

For one mask let $W=2^{\cl{\log w}}$, $z=1-1/W$. In
\eqref{eq:guard} we have
\[
 2(1-z)\ge 1/w,\quad z^{uw-d}\ge4^{-m},\quad
 1-z^w\ge1-e^{-1/2}>1/4 .
\]
Here $(1-1/W)^W\ge1/4$ for $W\ge2$ and $w\le W<2w$.
Also $A=\binom{H-1}{\fl{H/4}}\ge2^{H/2-O(1)}$, using
$\binom ar\ge(a/r)^r$. It follows for $d\le m+w$ that
\[
 -\log B_D(U\cup S)
 \le (m+w)\log w + 4m+ H/2 +m+w+O(1)
 \le (3/2+o(1))H.
\]
Consequently $B_D\ge1/s$ at all required masks by heredity.

\subsection{Finding which coordinates to favor}
The learner is not given $w,m,H$ or the partition. For $n\ge1$
use $32n\cl{\log(12n)}$ independent uniform examples obtained by
membership queries. On a positive example delete ones greedily
as long as the answer stays positive. One pass suffices by
monotonicity. Keep the union $V$ of the resulting supports of size
at most $\cl{\log(4n)}$ and their maximum size $r$, initialized
to zero. It is safe in this application to skip an input if all
its ones lie in $V$ or if restricting its ones to $V$ already
gives one. Set $W=2^{\cl{\log(\max(2,r))}}$. Use mean $1-1/W$
on $V$ and $1/2$ elsewhere.

For large $w$ all guard primes are longer than the cutoff, and
the data terms have length $w$ below the cutoff. No mixed
support is minimal since~\eqref{eq:target} is a disjunction.
For each particular data group the probability that it succeeds
alone, with the guard false, is
\[
                  p(1-p)^{m-1}\Pr[Z<T]>\frac1{8m}
\]
for all large $w$, by $mp\to\lambda$ and~\eqref{eq:beta}.
If this group has not yet been recovered, such an example passes
both skip tests and can shrink only to the desired group.
A union bound gives probability at least $11/12$ of finding
every data group. Then $V$ is the data set and $r=w$.
Fresh randomness in Theorem~\ref{th:upper} gives overall success
probability at least $(11/12)(5/6)>2/3$. Using the more generous
threshold $s^{-2}$ works as well. This proves part~1 of
Theorem~\ref{th:main}. The trial has a polynomial clock on
every promised input, with the possibility of failure outside
its success condition.

\section{Laws fixed in advance}\label{sec:fixed}

We first give a bound for any fixed catalogue. It will also give
a tradeoff for thresholds much smaller than $1/s$. The event of
success of this bound is over the uniform permutation hiding the
positions in~\eqref{eq:target}. It depends on the catalogue.
In particular, the result does not take a union over catalogues
chosen after seeing the permutation.

\begin{lemma}[Placement]\label{le:place}
Let $C\ge1$ be fixed. For any catalogue $\calL$ of at most $s^C$
laws independent of the permutation, with probability $1-o(1)$
the following holds simultaneously. For every $D\in\calL$
and every mask $S$ meeting at least $u$ data groups, with
$1\le u\le m$, one has
\begin{equation}\label{eq:placement}
 B_D(S)\le
 \frac{2^{(2C+4)H}}{\binom{(w-1)u+h}{h}},
                  \qquad h=\fl{H/4}.
\end{equation}
\end{lemma}
\begin{proof}
By heredity keep one coordinate from each of $u$ groups and
no other bits. Specify these choices in the original groups
before the permutation. There are at most $(w+1)^m\le2^H$
such specifications over all $u$.

Fix the face and a completed word of the estimator of
Lemma~\ref{le:face}. They are independent of the permutation.
For a positive contribution all $K=(w-1)u$ other bits of the
chosen groups must be one. Also the guard must be false, so
at least $h$ guard positions are zero. These conditions are only
necessary. We have ignored the requirement that the selected
bits be free, and have ignored the other groups.
For any specified $h$ guard positions, the probability of this
zero and one pattern is at most $\binom{K+h}{h}^{-1}$.
Condition on the image set of the $K+h$ positions. If it contains
exactly $h$ zeros, only one of the equally likely placements
of the $h$ designated positions works. Otherwise the probability
is zero.

There are at most $2^H$ choices of guard positions. After
averaging also over the face and the completion, the expected
score of the small mask is at most
$2^H/\binom{K+h}{h}$. Markov's inequality at the right hand
side of~\eqref{eq:placement}, summed over the at most $2^H$
specifications and $2^{2CH}$ laws, leaves failure probability
at most $2^{-2H}$. Extending to supersets proves the result.
\end{proof}

\begin{corollary}\label{co:small}
There exists $B_C$ such that on the event of
Lemma~\ref{le:place} every mask with score at least
$s^{-C}/2$ under a catalogue law meets fewer than
$\cl{B_C H/w}$ groups.
\end{corollary}
\begin{proof}
At $u=\cl{B_C H/w}$ we have $K\ge B_CH/2$ for $w\ge2$.
The denominator in~\eqref{eq:placement} is at least
$(1+K/h)^h\ge(1+2B_C)^{H/5}$ for large $H$. Choose $B_C$
with $\log(1+2B_C)>5(4C+5)$.
\end{proof}

The corollary allows the extra factor of two in the threshold
for an empirical collection. It applies to any choice from the
catalogue, including choices based on preceding answers.
For a randomized catalogue chosen independently of the hidden
positions, condition on that catalogue and average the bound.
In particular some permutation defeats such a random choice with
probability $1-o(1)$.
\subsection{The cost of reaching more groups}
In the following estimates the catalogue used in the lower bound
is allowed to depend on the parameters, with at most $s^C$ laws.
The positive result uses no hidden information.

\begin{proposition}\label{prop:range}
There is a constant $R_C$ such that, simultaneously for
$R_C H/w\le u\le m$ on the event of Lemma~\ref{le:place},
any mask meeting at least $u$ groups has
\[
               -\log B_D(S)=\Omega(H\log(1+uw/H))
\]
for every catalogue law $D$, with $-\log 0=+\infty$.
Conversely, for each $H/w\le u\le m$ there is a common mean
on \emph{all} coordinates such that the product law gives
\[
               -\log B_D(S)=O(H\log(1+uw/H))
\]
for every mask using at most $m+w$ data bits in at most $u$
groups, with any subset of the guard. Here the learner may be
given $w,m,H$ for specifying the common mean.
\end{proposition}
\begin{proof}
The lower bound follows from~\eqref{eq:placement} since
$\binom{K+h}{h}\ge(1+K/h)^h$ and $h\ge H/5$.
Take $R_C$ large enough to absorb $(2C+4)H$.
For the upper bound write $r=uw/H$ and choose a dyadic
$\delta$ with $1/(4r)<\delta\le1/(2r)$. Use $z=1-\delta$
as the common mean. It suffices to include the whole guard
in the mask. Formula~\eqref{eq:guard} now acquires the extra
factor $(2\delta)^H$ for the guard being free.
For $v\le u$ met groups, $d\le m+w$ data bits and large $w$,
\[
 (2\delta)^{H+d}\ge (2r)^{-H-d},\quad
 z^{vw-d}\ge e^{-2\delta uw}\ge e^{-H},\quad
 1-z^w\ge 1-e^{-H/(4u)}\ge 1/2 .
\]
The last factor of~\eqref{eq:guard} is at least $2^{-H-d}$.
Using $m+w=O(H)$ gives the claimed bound.
\end{proof}

In particular, for one mask reaching a fixed positive fraction
of the groups the scale of negative log score is $H\log w$ for
the best laws fixed in advance, compared with $O(H)$ for the
law found from the oracle. For the original uniform law the
negative log score is of order $mw$ for such masks. Apply~\eqref{eq:bare} to their
data parts and~\eqref{eq:guard} to the full set, using heredity. These are score estimates. They impose no obligation
on an arbitrary algorithm to spend time proportional to the
reciprocal of the score.

\section{What an accurate tree must remember}\label{sec:cut}

Fix $0<c<1/8$ small enough that $be^{4c\lambda}<1/2$, where $b$
is from~\eqref{eq:beta}. Put $t=\fl{cm}$. For some $\gamma>0$,
for all large $w$ and \emph{every} restriction $Q$ meeting at
most $2t$ data groups, we have
\begin{equation}\label{eq:minor}
             \Pr[F_Q=0]\le(1-p)^{m-2t}\le1/2-\gamma .
\end{equation}
Indeed the other groups are untouched. This bound costs nothing
for overwriting even all the guard positions.

\begin{lemma}\label{le:cut}
For every tree $h'$ of uniform error at most $\eps$ there is
a set of internal nodes, no one above another, of total
probability at least $(b-\eps)/4$ on which the following holds.
For the path $\pi$ to any such node, both $h'_\pi$ and $F_\pi$
are at distance at least a fixed positive constant from both
constant functions and from every $F_Q$ with $Q$ meeting at most
$t/2$ groups. The same nodes work for all such $Q$.
\end{lemma}
\begin{proof}
Stop just before asking a bit of the $(t+1)$-st distinct data
group, or at a leaf if reached earlier. Let $\pi$ be the
resulting history. With repeated tests use the actual probability
of the history, and overwrite all its tested bits in subsequent
evaluations. Conditional on $\pi$ the untested bits are independent
and fair. Write $a=b-\eps$, and define
\[
 \Delta_\pi=\ee\big[\ind_{\{h'=0\}}(1-2F)\mid\pi\big].
\]
This measures improvement on predicting one. By~\eqref{eq:beta},
$\ee\Delta_\pi=\beta-\dist(h',F)\ge 3a/4$ for large $w$.
Since $\Delta_\pi\le1$, histories with $\Delta_\pi\ge a/2$
have total probability at least $a/4$.

At such a history the probabilities of both $h'=0$ and $F=0$
are at least $\Delta_\pi$ conditionally. Also
\[
  \Delta_\pi\le\ee[1-2F\mid\pi]+\Pr[h'=1\mid\pi]
               \le\Pr[h'=1\mid\pi]
\]
by~\eqref{eq:minor}, which gives $\Pr[F=1\mid\pi]>1/2$ as well.
The two remaining functions thus have both labels of probability
at least $a/2$. We are at an internal node and exactly $t$ data
groups have been touched.

Fix $Q$ as in the lemma. Select $r=\cl{t/2}$ of the touched
groups with no pin of $Q$. In each select one already tested bit.
On a fresh uniform input the two remaining functions ignore each
of these selected bits. In $F_Q$ the selected groups are intact.
Let $A_0$ be the event that the guard and every other group fail
in $F_Q$. If $\Pr[A_0]<a/4$, the zero mass of $F_Q$ is less than
$a/4$ and both distances are at least $a/4$.

Otherwise, $A_0$ is independent of all the selected groups.
Call a selected group ready if all its $w-1$ other bits are one.
With probability at least
\[
                   (a/4)r(2p)(1-2p)^{r-1}
\]
the event $A_0$ holds and exactly one selected group is ready.
On this event $F_Q$ equals its selected bit. The event and the
choice of that bit do not inspect the bit. The other two functions
ignore it, so each disagrees with probability one half conditionally.
The resulting lower bound is bounded away from zero since
$rp\to c\lambda/2>0$. All bounds are uniform in $Q$.
\end{proof}

By Corollary~\ref{co:small}, $k$ available masks together meet
at most $k\cl{B_CH/w}$ data groups. This is at most
$t/2$ if $k\le c_{\eps,C}w/\log w$ for a sufficiently small
constant $c_{\eps,C}$. Lemma~\ref{le:cut} proves part~2 of
Theorem~\ref{th:main}.

\section{Two local optimization procedures}\label{sec:collapse}

Suppose the table contains $F$, the two constants and only entries
of the form $F_Q$ with at most $t$ data groups touched, apart from
the constants. From every nonzero entry $g$, after any further
$t$ tests, the probability of a one is still at least $1/2+\gamma$
by~\eqref{eq:minor}. We call this the majority condition. We use
depth and leaf \emph{upper} bounds, so stopping is always allowed.

\subsection{Minimizing prediction error for each entry}
In the assembly procedure of Wang~\cite[Lemma~I.1]{wang}, each
entry and budget stores a tree of minimum measured loss against
that entry among candidates formed in the preceding stages and
the two constant predictions. One stage can use a test and two
stored child trees from any entries, trying constant replacements
for repeated tests. Allow more generally a block of tests of
depth at most $t$ with a previously stored tree at each exit.
Constant substitutions in an attached tree must be consistent
for each repeated coordinate in that copy. This preserves a
function that is constant on the whole cube.

With true losses the stored tree for every nonzero entry always
computes one. At the zero entry it computes zero. Indeed this
holds initially. If all previous trees compute constants,
every candidate is equivalent to a tree of depth at most $t$.
Each reachable leaf at a nonzero entry has a strict majority
of ones, and predicting one everywhere is available.
The claim follows by induction regardless of ties among trees
computing the same function. It still holds if each comparison
loss is estimated within strictly less than $\gamma 2^{-t}$.
Any candidate computing a different function loses at least
$2\gamma 2^{-t}$ more, by the mass of one reachable leaf.
This precision can be obtained simultaneously by independent
examples and a union bound over trees of depth $t$, since the
logarithm of their number is $O(2^t\log(n+2))$ and $2^t\le s$.

\subsection{Minimizing transition costs}
Consider also the plan of Lemma~\ref{le:charge}, allowing a block
of depth at most $t$ per step. Within each block use fresh tests.
At each exit $\sigma$ the transition from $g$ to the chosen entry
$h$ costs $\dist(g_\sigma,h)$, weighted by the exit probability
in the block. Recursion starts afresh at that entry. Repetition
between blocks is permitted, as in the single-test plan.

\begin{proposition}\label{prop:floor}
With the majority condition, the minimum true cost from $F$ is
$\beta$ for every depth and leaf budget. Every minimizing plan
has label one at every leaf occurrence.
\end{proposition}
\begin{proof}
Set $V(0)=0$ and $V(g)=\Pr[g=0]$ for every other entry.
Use the same definition for the exit functions $g_\sigma$.
For a nonzero parent they are nonzero and their $V$-values
average to $V(g)$. For any $h\ne0$,
\[
              \dist(g_\sigma,h)+V(h)\ge V(g_\sigma).
\]
For $h=0$ the left hand side is at least $V(g_\sigma)+2\gamma$.
Stopping with zero at a nonzero entry also pays at least $2\gamma$
extra. Costs are nonnegative at the zero entry. Induction gives
the lower bound $V(F)=\beta$, attained by stopping with one.
All exits have positive weight within their block. Equality
therefore precludes both a transition to zero and a terminal zero
from any nonzero entry.
\end{proof}

In fact the label conclusion holds for nonnegative estimated
charges whenever a matching constant incurs zero terminal charge
and estimates against constants differ from their true values
by less than $\gamma$. At a nonzero parent an edge to zero could
be replaced by an edge to one with an immediate stop. The latter
has strictly smaller edge charge, zero terminal charge and no
larger leaf requirement. The same strict improvement applies at
a zero-labeled stop of a nonzero entry. This covers empirical
Hamming loss in the single-test implementation of
Section~\ref{sec:learn}, since $\xi\to0$. If identical empirical
profiles are merged, these comparisons are unchanged. Removing
repeated tests from an all-one plan cannot change its function.

Thus both procedures produce error $\beta>\eps$, or reject on
validation. This proves part~3 of Theorem~\ref{th:main}, reducing
$c_{\eps,C}$ further if needed. For estimated collections the
statements apply on the simultaneous event keeping all accepted
scores at least $\tau/2$ before downward closure. Corollary
\ref{co:small} includes this slack. Neither conclusion applies to
arbitrary algorithms given the table or to unrestricted choices
of predictors in Wang's lemma.

\begin{corollary}\label{co:budget}
For every comparison with fresh tests, error $e$ and internal
representatives drawn from this table, with root entry $F$,
\[
                            \beta\le e+2E.
\]
In particular, a truncation of any exact $s$-leaf comparator as in
Theorem~\ref{th:upper} has $E>3\eps/8$ for large $w$.
\end{corollary}
\begin{proof}
The plan in the first part of Lemma~\ref{le:charge} uses single
tests. Apply Proposition~\ref{prop:floor} and use $e\le\eps/4$
for the last assertion.
\end{proof}
\subsection{Optimizing the parameters of the search}
For the catalogues of Lemma~\ref{le:place}, consider the quantity
\[
                        k\log(2s/\tau)
\]
in the time bound of Theorem~\ref{th:upper}. To avoid the majority
condition, some union must meet more than $t$ groups. If
$k\ge\log w$, the displayed quantity is already at least
$2H\log w$. Otherwise some mask meets $u\ge t/k$ groups.
Here $uw/H=\Omega(w/(\log w)^2)$, so Proposition~\ref{prop:range}
gives $\log(1/\tau)=\Omega(H\log w)$. Conversely the common mean
of that proposition with $u=m$ supplies all the representatives
of Section~\ref{sec:positive} for $k=1$ with this order of
negative log score. The choice from the oracle reduces the
displayed parameter to $O(H)$. This comparison is about the
sufficient running-time expression. It gives no lower bound on
the work of a different implementation.

\section{An exact example with no score cutoff}\label{sec:example}

One may try to avoid a probability threshold by taking every
subset of a monomial of the real multilinear polynomial of an
increasing function. This family, called the shadow in~\cite{forget},
is sometimes small. We show that even without a leaf budget,
using just one member per representative can make exact
computation impossible. This issue is distinct from missing a
small but positive score.

We encode a set by the integer having ones on its elements, with
positions numbered from zero. A term means the conjunction on
the encoded set. Let $g$ on six bits be the disjunction of the
terms
\[
                       23,25,26,28,37,38,43,44,52,56 .
\]
Let $G$ be obtained by replacing bit $i$ with the conjunction of
bits $i$ and $i+6$.

\begin{proposition}\label{prop:finite}
There is no exact tree for $G$ in which every internal remaining
function equals $G_\rho$ for a restriction on a member of the
shadow. Two members suffice, and the unrestricted minimum is
$119$ leaves.
\end{proposition}
\begin{proof}
We give the small finite calculation and a reduction to its
six-variable part. For a function $f$ compute the coefficients
and their downward closure by
\[
 c_A=\sum_{B\subseteq A}(-1)^{|A|-|B|}f(1_B),\qquad
 \calD_f=\{S:\exists A\supseteq S,\ c_A\ne0\}.
\]
For $g$ this gives exactly the masks containing neither $15$
nor $51$ as a subset. For $G$ a mask belongs if and only if the
set of pairs it touches belongs to $\calD_g$, by substitution of
the monomials. In particular the lifts of $61$ and $62$ obtained
by taking both bits in each indicated pair cover all positions.

For an auxiliary stricter rule require the representative mask
\emph{together with the next test} to be in the shadow. At a
nonconstant table $u$ on the original cube define $I(u)$ by the
following loop. Initialize each set to empty.
\begin{enumerate}
\item For each $M\in\calD_f$ and $B\subseteq M$ form the table
$u(x)=f((x\setminus M)\cup B)$, identifying inputs with sets.
\item Add to $I(u)$ all $i\notin M$ with $M\cup\{i\}\in\calD_f$.
For the ordinary one-member rule add all $i\notin M$.
\end{enumerate}
Compute $P(u)=1$ for constants and otherwise use
\[
 P(u)=\min_{\substack{i\in I(u)\\u_{i=0}\ne u_{i=1}}}
                   \big(P(u_{i=0})+P(u_{i=1})\big),
                  \qquad \min\varnothing=\infty .
\]
This is a finite recursion by the number of relevant variables.
Omitting tests on irrelevant variables loses nothing since
either child computes the same function. For the unrestricted
calculation set $I(u)$ to all positions at every table.
The loop and recurrence give
\[
\begin{array}{c|r|r|r|r|r|r}
 f &|\calD_f| &\text{all residuals}&
   \text{represented}&P_{\rm strict}&P_{\rm one}&P_{\rm all}\\ \hline
 g &57&186&184&\infty&19&19\\
 G &2233&10550&5440&\infty&\infty&119
\end{array}
\]
The two middle counts of functions include constants.
For a second way of reproducing the calculation, use lists of
terms as keys. Drop every term containing a fixed zero, delete
fixed ones from the remaining terms, and retain the distinct
inclusion-minimal results. This canonical form gives the same
recurrence since the minimal positive supports determine an
increasing function.

Here is why the strict failure for $g$ already implies the
ordinary failure for $G$. Suppose we have an ordinary one-member
tree for $G$ and suppress repeated tests. Simulate it, answering
the first question in each pair by one and the second by the
logical input bit. This is a tree for $g$, since unfinished
pairs can be completed consistently with either logical value.
If a logical query is irrelevant, keep one of its children and
treat that query as fixed in the simulation.

Just before a relevant logical query $i$, the physical remaining
function ignores the first bit of pair $i$ and depends on the
second. Indeed setting both copies of each pair equal, before
overwriting the previous answers, gives the logical remaining
function. Thus every physical representative pins a bit of pair
$i$, since otherwise it would be symmetric in that pair.
It cannot pin the second bit. On the diagonal the representative
pins a logical bit to zero if it fixes either copy to zero,
and to one if it fixes both to one. A lone one leaves a free bit.
So the logical representative together with the next test $i$ is
supported on the pairs touched by the physical mask. This gives
a strict tree for $g$, a contradiction.
\end{proof}

\section{Checks and limitations}

On the OR of five disjoint pairs of bits, use the uniform score
with threshold $1/8$. Formula~\eqref{eq:bare} without the guard
leaves exactly the 16 sets meeting at most one group. There are
18 table functions including constants. After one more test a
nonzero entry still has at least $592$ positive inputs among
$1024$, because at least three pairs are intact. The exact
minimum cost at the root is $243/1024$. The minimizing procedure
returns one before validation and rejects at tolerance $1/8$.
The unrestricted minimum exact size is $63$ by the same
two-cofactor recurrence as in Section~\ref{sec:example}.

As a check on the opposite behavior, use the OR of two disjoint
conjunctions of length three. With mean $3/4$ and a collection
test accepting at $3/128$, the exact table scores retain 22 masks.
A minimizing plan of cost $7/256$ in the single-test search
produces an exact 13-leaf tree after conversion. The cost can
therefore overestimate actual prediction error. The argument
in Section~\ref{sec:collapse} needs the label conclusion to
establish failure of the predictor itself.

The lower bound concerns the specified collections and uses
of representatives. In fact, on the family~\eqref{eq:target}
all data records of at most $m+w$ bits can be covered by
enumerating all subsets of the whole input of this size or less.
There are $2^{O(m\log w)}$ such subsets. The guard can be handled
separately by the original score. This gives another polynomial
search outside the limited construction. What remains open for
general monotone targets is how to find a polynomial-size table
with enough useful representatives in polynomial time, or to
learn without such a table.

\subsection{Choosing a distribution without a time bound}
The following observation separates the question of finding
faces from the question of whether they exist.

\begin{proposition}
For any finite nonempty family $\mathcal A$ of masks of size at
most $d$ with $q_f(S)>0$ for each $S\in\mathcal A$, there exists
a law $D$ supported on at most $|\mathcal A|$ faces such that
\[
              B_D(S)\ge 2^{-d}/|\mathcal A|
                 \qquad(S\in\mathcal A).
\]
Conversely, if $B_D(S)\ge\tau>0$ for some law $D$, then
$q_f(S)>0$ and $|S|\le\log(s/\tau)$.
\end{proposition}
\begin{proof}
For each $S$ choose an exterior whose $S$-table has positive
$j$. Such an exterior exists by Lemma~\ref{le:face} for the
full cube. Take the face with exactly $S$ free and this fixed
exterior. Its contribution to the score at $S$ is at least
$2^{-|S|}$, since a tree testing all bits on some input has at
least one such input in a table of size $2^{|S|}$. Average the
chosen faces with equal weights. Conversely, a positive score
requires some exterior with positive $j$. The uniform exterior
law assigns this exterior positive mass. The width bound is
Lemma~\ref{le:face}.
\end{proof}

Thus for a single comparison tree, a fixed number of masks per
internal node, and polynomially many nodes, logarithmic width
and positive $q_f$ would suffice for the existence of a law with
polynomially bounded reciprocal score. This statement supplies
neither the masks nor their witnessing exteriors. In particular,
the placement bound of Section~\ref{sec:fixed} relies essentially
on the order of the quantifiers.

\end{document}